\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.23in,right=1.23in,top=1.05in,bottom=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,hyperref}
\definecolor{ocean}{HTML}{075F68}
\definecolor{ink}{HTML}{172C40}
\hypersetup{colorlinks=true,urlcolor=ocean,linkcolor=ocean,citecolor=ocean,
 pdfauthor={Jon McBee},pdftitle={Exchange inequalities and the correlation constants of fields}}
\makeatletter
\def\ps@research{%
 \def\@oddhead{\vbox{\hbox to\textwidth{\footnotesize\color{ocean}\bfseries MATROID CORRELATION\hfil\mdseries\color{ink}JON MCBEE}\vskip 3pt\color{ocean}\hrule}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hbox to\textwidth{\footnotesize\color{ocean}Unrefereed preprint\hfil 12 December 2026\quad $\cdot$\quad \thepage}}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\head}[2]{{\large\bfseries\color{ink}#1\quad #2}\par\vspace{1mm}}
\newcommand{\labelt}[1]{\textbf{\color{ocean}#1}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathcal I}
\newcommand{\Sx}{\mathcal S}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\mt}{\mathrm{Mat}}
\newcommand{\rref}[2]{\textbf{[#1]}\enspace #2}
\newcommand{\br}{\par\vspace{3pt}}
\begin{document}
\fontsize{10.95}{14.65}\selectfont
\color{ink}
\thispagestyle{plain}
{\fontsize{23}{27}\selectfont\bfseries Exchange inequalities and the\\correlation constants of fields\par}
\vspace{5pt}
{\large\bfseries Jon McBee}\quad Independent Researcher, Coracle\hfill
\href{https://orcid.org/0009-0000-7524-4470}{\small 0009-0000-7524-4470}\par
{\small\color{ocean} UNREFEREED PREPRINT\quad $\cdot$\quad 12 DECEMBER 2026}
\br
\labelt{Abstract.} We bound the odds ratio for two elements of a random weighted
matroid basis by $(3+2\sqrt2)/4$. Signed transfers between basis cliques give a
stronger bound over finite fields. Comparing it with explicit families shows
that the binary field uniquely minimizes the correlation constant up to isomorphism.

Choose a basis of a finite matroid with probability proportional to the product of
its positive element weights. Fix distinct elements $e,f$, each present in some
bases and absent in others. Let $N_{ab}$ be the total basis weight for which their
membership indicators are $a,b$, in that order. Define
\[
 R_{ef}=\frac{N_{11}N_{00}}{N_{10}N_{01}}.
\]
Both factors in the denominator are positive. Starting with a basis containing
$e$, exchange out $f$ if necessary using a basis omitting $f$. Interchange the marks
for the other factor. Multiplying the weight of either mark by any positive number
leaves the ratio unchanged.

Huh, Schr\"oter and Wang [1] take the supremum over pairs and weights, then over
all matroids, or only those representable over a field $K$. Write these constants
as $\alpha_{\mt}$ and $\alpha_K$. Their Theorem 5 gives $R_{ef}\le 2(1-1/d)$
in rank $d$. The rank-independent estimate below can be combined with that bound by taking the smaller value. After Theorem 7 they ask whether $\alpha_K$ depends on $K$.
Here the answer is yes.

\br
\labelt{Theorem 1.} For finite matroids with arbitrary positive real weights,
\[
 \boxed{\displaystyle \frac43\ \le\ \alpha_{\mt}\ \le\
 \frac{3+2\sqrt{2}}4 = 1.45710678\ldots}
\]
For a finite field $K$ of order $q$,
\[
 \boxed{\displaystyle \frac{4q}{3q+1}\le\alpha_K\le
 \left[1-(1-1/q)(3-2\sqrt{2})\right]^{-2}.}
\]
In particular $\alpha_K<4/3$ for $q\le4$, whereas $\alpha_K\ge4/3$ for
\emph{every} infinite field. The latter lower bound follows from the construction
of Divoux and Wang [2]. We include a proof over arbitrary infinite fields.

\br
\labelt{Scope.} The exact supremum and the conjecture $\alpha_{\F_2}=8/7$
from [1] remain open. Section 5 gives strict $R_{ef}<4/3$ for a class
containing the distinguished pairs in the free constructions of [2].

\vfill
{\small\labelt{AI disclosure.} OpenAI Codex was used extensively for mathematical
discovery, proof development, Lean formalization, checking and manuscript preparation.}
\newpage
\head{1}{Two families of cliques}
Give every element weight one for now. Suppose the rank is $m+1$. Working on the
remaining ground set $E$, strip the marks from the bases and define
\[
\begin{array}{lll}
 \I=\{I:I+e+f\text{ is a basis}\}, &|\I|=i,& |I|=m-1,\\
 \Sx=\{S:S\text{ is a basis}\}, &|\Sx|=s,& |S|=m+1,\\
 Q=\{B:B+f\text{ is a basis}\}, &|Q|=b,& |B|=m,\\
 P=\{B:B+e\text{ is a basis}\}, &|P|=p,& |B|=m.
\end{array}
\]
Here $+$ and $-$ denote insertion and removal. We may assume $i,s>0$.
Set $L=Q\setminus P$, $D=P\setminus Q$, $O=P\cap Q$, with sizes $u,v,w$.
Thus $b=u+w$, $p=v+w$ and $R_{ef}=is/(bp)$.

For each $I\in\I$ form the lower clique $Q_I=\{B\in Q:I\subset B\}$.
For $S\in\Sx$ form the upper clique $Q_S=\{B\in Q:B\subset S\}$.
They are nonempty by exchanging $e$ out of $I+e+f$ towards $S$, or
$f$ into $S$ from $I+e+f$. Join two members of $Q$ if they share a
clique of either kind.

\br
\labelt{Lemma 2.} Each connected component of this graph contains the same
number of lower cliques, and the same number of upper cliques. Count cliques
with their indices, including singleton cliques.

\emph{Proof.} The family $Q$ is the set of bases of $(M/f)\setminus e$. Its ordinary basis graph is connected by basis exchange. Suppose $X$ and $X'=X-x+y$ are ordinary
neighbors in distinct components. We show that the transposition $(x\,y)$
carries the whole component of $X$ onto that of $X'$.

If $X\in Q_I$, then $x\in I$, since otherwise $X'\in Q_I$. Exchange $x$
out of $I+e+f$ towards $X'+f$. The only alternative to inserting $y$ gives
$X-x\in\I$, which would connect the two components. Hence
$I'=I-x+y\in\I$. Also $I+y\notin Q$, as this would lie in both cliques.
Every $Z=I+z\in Q_I$ therefore lacks $y$. Exchange $e$ out of $I'+e+f$
towards $Z+f$. Inserting $x$ is excluded by $I+y\notin Q$. Thus
$Z-x+y=I'+z\in Q_{I'}$.

For $X\in Q_S$ use the dual argument. Explicitly $y\notin S$ and $X+y$
cannot be in $\Sx$. Exchange $y$ into $S$ from $X'+f$. The only possible
removal is $x$, so $S'=S-x+y\in\Sx$. Then $S-x\notin Q$, since it
would lie in both cliques. Every $Z=S-z\in Q_S$ contains $x$. Exchanging
$f$ into $S'$ from $Z+f$ must remove $z$, giving $Z-x+y\in Q_{S'}$.

At each step the transported neighbors still belong to different components.
Induct along paths and reverse the transposition for the inverse. Ordinary
connectivity now proves the lemma.\hfill$\square$

\newpage
\head{2}{Balancing and the exchange identity}
Put $t=\sqrt{is}$, $\sigma=\sqrt{t/i}$ and $\tau=\sqrt{t/s}$, so
$\sigma\tau=1$. Write $h_I,h_S$ for the averages of $h:Q\to\R$ on the
cliques. At incidences define the signed numbers
\[
 \alpha_{BI}=\sigma/|Q_I|+h_I-h_B,\qquad
 \beta_{BS}=\tau/|Q_S|+h_B-h_S.
\]
Each lower clique has total $\sigma$, each upper clique total $\tau$.
Choose $h$ so that
\begin{equation}
 W_B=\sigma\sum_{I\subset B}\alpha_{BI}
     =\tau\sum_{S\supset B}\beta_{BS}.
\end{equation}
Indeed the operator on $h$ is the sum of the projections subtracting the clique
means on their cliques, extended by zero off each clique, with positive
coefficients $\sigma,\tau$. The kernel consists of functions constant on each
component. The right side has sum zero on each component by Lemma 2 and
$i\sigma^2=s\tau^2=t$. Symmetry gives solvability. In particular
$\sum_{B\in Q}W_B=t$.

Expand $\sum W_B^2$ using the product of the two expressions in (1).
Each term corresponds to $I\subset B\subset S$. Write $A$ for the other
intermediate set. In the rank-two contraction $M/I$, the marks are independent,
as are the two elements of $S-I$. If $A\notin Q$, its completion element is
parallel to $f$, so $A\in D$.

\br
\labelt{Missing intermediates.} Fix $A\in D$. The set $A$ is independent in
$M$, spans $f$ and does not span $e$. Remove $f$ from the unique circuit in $A+f$
to obtain $C$. Set $Y=E\setminus\cl_M(A)$. The triples with other
intermediate $A$ form the full rectangle
\[
 I=A-y,\quad S=A+x,\quad B=A-y+x,\qquad y\in C,\quad x\in Y .
\]
For $y\in C$, $I+f$ is independent with the same closure as $A$, so $I\in\I$
and exactly the insertions in $Y$ give $Q_I$. For $x\in Y$, the fundamental
circuit of $f$ in $S+f$ is $C+f$, giving all of $Q_S$. Conversely, the two
independence conditions force $x\in Y$ and $y\in C$.

Let $H_{yx}=h_{A-y+x}$ and let $P_r,P_c$ subtract row and column means.
These are commuting orthogonal projections for the Frobenius inner product.
The contribution is
\begin{align*}
 \left\langle \frac{\sigma}{|Y|}\mathbf 1-P_rH,\,
               \frac{\tau}{|C|}\mathbf 1+P_cH\right\rangle
  &=1-\|P_rP_cH\|^2\le1 .
\end{align*}
Here $C$ is nonempty because $f$ is a nonloop, and $Y$ is nonempty because an unmarked basis exists. Thus these rectangles contribute at most $v$.
\newpage
\head{3}{What each exchange costs}
\labelt{Two intermediates.} If $A=B'\in Q$, the expansion contains both $B$
and $B'$. Call this unordered pair a swap. Its lower and upper indices are
uniquely $I=B\cap B'$ and $S=B\cup B'$. Abbreviate the transfers at $B$ by
$\alpha,\beta$ and those at $B'$ by $\alpha',\beta'$. They satisfy
$\alpha+\beta=\alpha'+\beta'$ because the potentials at the middle sets cancel.
Consequently
\[
 \alpha\beta+\alpha'\beta'
 =\alpha\alpha'+\beta\beta'-(\alpha-\beta')^2.
\]
In a lower clique $Q_I$, partition the completions according to their parallel
classes in $M/I$. Swaps join exactly pairs in different classes, since the union
must be a basis. The members of $L$ constitute the class parallel to $e$, when
present. Dually, take complements and interchange the marks in the dual.
This gives the same conclusions for each upper clique $Q_S$.

Let $m_{Ic}$ denote the sum of $\alpha$ in class $c$ of $Q_I$ and $n_{Sc}$
the sum of $\beta$ in class $c$ of $Q_S$. The sum of $\alpha\alpha'$ over swaps
in $Q_I$ is $(\sigma^2-\sum_c m_{Ic}^2)/2$. The dual formula holds upstairs.
Adding the rectangle contributions gives the exact identity
\begin{equation}
\begin{split}
 t+v={}&\sum_{B\in Q} W_B^2+\frac12\sum_{I,c}m_{Ic}^2
                   +\frac12\sum_{S,c}n_{Sc}^2 \\
       &+\sum_{\text{swaps}}(\alpha-\beta')^2
           +\sum_{A\in D}\|P_rP_cH_A\|^2 .
\end{split}
\end{equation}
No sign condition on the transfers is needed.

\labelt{Class budget.} Suppose each clique has at most $k\ge1$ classes in $O$.
For a representation over $\F_q$ take $k=q-1$, since the rank-two line
has at most $q+1$ points and the two mark directions are excluded.
For arbitrary matroids take a finite upper bound or let $k=\infty$ with
$1/k=0$. Set $\ell=\sum_L W_B$ and $j=\sum_O W_B=t-\ell$.
The $L$-class totals below sum to $\ell/\sigma$ and those above to $\ell/\tau$.
Apply Cauchy--Schwarz to each list, and then to the $O$ classes, to get
\begin{equation}
 \sum_{Q}W_B^2+\frac{\ell^2}{t}+\frac{j^2}{kt}\ \le\ t+v.
\end{equation}
In particular, minimizing again over the two parts of $Q$ gives the symmetric
constraint
\begin{equation}
 \boxed{\displaystyle \frac{u}{t+u}+\frac{v}{t+v}
       +\frac{w}{t+w/k}\ \ge\ 1.}
\end{equation}
Indeed (3) bounds $\ell^2(1/u+1/t)+j^2(1/w+1/(kt))$. Apply weighted
Cauchy--Schwarz to $t=\ell+j$ and divide by $t(t+v)$. Omit terms for empty parts.

\newpage
\head{4}{The scalar bound and the field parameter}
Write $r=\sqrt b$, $y=\sqrt p$, $g=\sqrt{b+p}$, $\delta=r+y-g$.
Use two constants $a,c$ with $a-c=g-y$.
Multiply (3) by $b$ and bound each square by a supporting line. Specifically,
\begin{align*}
 b\sum_Q W_B^2
   &\ge 2ry\ell+2rgj-pu-(b+p)w,\\
 b\left(\frac{\ell^2}{t}+\frac{j^2}{kt}\right)
   &\ge 2r(a\ell+cj)-(a^2+kc^2)t .
\end{align*}
For $k=\infty$ put $c=0$ and replace $kc^2$ by zero. The coefficients of
$\ell$ and $j$ add to the same value. Since $v=p-w$ and $u=b-w$,
\[
 2bp\ge (2rg-r^2-a^2-kc^2+2rc)t.
\]
Put $\lambda=k/(k+1)$, interpreted as $1$ at infinity. Choosing
$c=\delta/(k+1)$ and $a=r-\lambda\delta$ turns the last inequality into
\begin{equation}
 2bp\ \ge\ (2ry-\lambda\delta^2)t.
\end{equation}
As $r+y\le\sqrt2\,g$,
\[
 \frac{\delta^2}{2ry}
 =\frac{r+y-g}{r+y+g}\le
 \frac{\sqrt2-1}{\sqrt2+1}=3-2\sqrt2.
\]
Divide (5) by $2ry$ and square to obtain
\[
 \frac{is}{bp}\le [1-\lambda(3-2\sqrt2)]^{-2}.
\]
The case $\lambda=1$ gives $(3+2\sqrt2)/4$. For $\lambda=1-1/q$ the
right side increases in $q$ and is below $4/3$ at $q=4$.

\br
\labelt{Weights.} Normalize the two mark weights to one. Approximate the
other weights by positive rationals with a common denominator. Scaling them
to integers multiplies $i,s,b,p$ by respective powers $m-1,m+1,m,m$ of that
denominator, preserving the ratio. Replace each unmarked element by that
many parallel copies. Bases over each original basis are counted by the
product of its multiplicities. A representation simply repeats columns.
This proves the upper bounds for positive rational weights, and continuity
proves them for all positive real weights.

The same argument preserves (4) with $u,v,w$ interpreted as total weights of
the stripped sets. Parallel copies introduce no extra directions in a lower
clique. In an upper clique, a basis $S$ contains at most one copy of each
element, and its deletion choices are unchanged.

\newpage
\head{5}{The free construction and the lower endpoint}
\labelt{Comparable pairs.} Suppose $Q\subseteq P$, so $u=0$ and $w=b$.
Use a finite $k$ in (4). Then
\[
  t^2\le b(p-b)+(1-1/k)bt < b(p-b)+bt .
\]
The strict inequality uses $t>0$. Thus
$bp>t^2-bt+b^2=3t^2/4+(b-t/2)^2$. If $t=0$ the odds vanish.
This proves strict $R_{ef}<4/3$ for either orientation of comparable families,
including all positive weights.

For a rank-$m$ seed $N$, freely extend by $e$, then freely coextend by $f$.
Bases containing $f$ are obtained from bases of the free extension. Bases
omitting $f$ are its spanning $(m+1)$-sets, by duality. Therefore $Q$ is
the seed basis family and $P$ consists of the $m$-sets of rank at least
$m-1$. The families $\I,\Sx$ are the independent $(m-1)$-sets and
spanning $(m+1)$-sets of $N$. Set
$F=is/b^2-(p/b-1)$ and $x=\sqrt{is}/b$. We have proved $F\le x$ for
\emph{every} seed, strictly if $is>0$. In particular the strict
inequality $F>x$ fails even for connected seeds.

\br
\labelt{Divoux and Wang's lower bound [2].} Take two copies of $U_{d,2d}$.
Put $H=\binom{2d}{d}$, $J=\binom{2d}{d-1}=\binom{2d}{d+1}$. Distributing
the subset sizes over the blocks gives
\[
 (s,p,b,i)=(2HJ,H^2+2J^2,H^2,2HJ),\qquad
 R_{ef}=\frac{4d^2}{3d^2+2d+1}\ \longrightarrow\ \frac43 .
\]
In $P$ the possible sizes are $(d,d)$, $(d-1,d+1)$ and $(d+1,d-1)$.
In the two adjacent layers only one size differs from $d$.

For completeness let $K$ be any infinite field. In each copy of $K^d$ take
$2d$ distinct Vandermonde columns, and reserve a further point $v$ of the
same curve. Use the direct sum of the two blocks and add $e=(v,v)$ and the
zero column $f$. On a set of $2d+1$ columns at least one block has $d$ or more entries. The new $e$ completes the other block when it has
$d-1$ columns. A larger deficiency cannot be
filled. Append a generic row. For any $2d+1$ columns, full rank now means
that their old rank was $2d$. On each such set of old rank $2d$, choose the new row outside the old row space. Each forbidden condition defines a proper
subspace in the space of all rows, and a finite union of proper subspaces
cannot cover it. This gives precisely the four families just counted over $K$.

This gives the asserted lower bound over infinite fields and hence for
$\alpha_{\mt}$.

\newpage
\head{6}{A lower bound over a fixed finite field}
Let $|K|=q$ and $d\ge1$. Put $u=(1,0,\ldots,0)\in K^d$. In
$K^d\oplus K^d\oplus K$ take two blocks with one labelled copy each of
\[
 (x,0,z)\quad\text{and}\quad (0,x,z),\qquad (x,z)\in K^d\times K.
\]
Adjoin $e=(u,u,0)$ and $f=(0,0,1)$. This gives a rank-$(2d+1)$ matroid
with loops and parallel elements allowed.

\labelt{One block.} In $K^d\times K$ use external marks $a=(u,0)$ and
$f=(0,1)$. Write $B,I,U$ for the numbers of bases with just $f$, with both,
and with neither, respectively. Counting ordered bases gives
\[
 B=\frac{\prod_{k=1}^{d}(q^{d+1}-q^k)}{d!},\qquad
 I=\frac{dB}{q^{d+1}-q},\qquad U=\frac{(q^{d+1}-1)B}{d+1}.
\]
For $I$, single out one ordinary element in a basis containing $f$ alone.
Any vector outside $Kf$ can occur and all have equally many completions.
For $U$, single out a nonzero vector in a basis without marks.

Call the $B$ stripped bases $Q$. The span of each member is the graph of
a linear functional $h$ on $K^d$. Shearing the last coordinate makes $h(u)$
uniform on $K$. Interchanging marks shows that the count with just $a$ is
also $B$. A member of $Q$ fails to complete with $a$ exactly when $h(u)=0$.
Thus $B/q$ of the stripped bases with just $a$ lie outside $Q$.

\labelt{Two blocks.} The four counts in order $00,10,01,11$ are
\[
 \big(2BU,\quad 2IU+(1+1/q)B^2,\quad B^2,\quad 2IB\big).
\]
Contracting $f$ gives the two separate projections, with or without the
extra column $(u,u)$. Without either mark one block must have full rank
$d+1$ and the other must give a basis in projection. With $e$ alone, unequal
block sizes contribute $2IU$. At equal sizes, when the first block belongs to
$Q$, contracting it leaves a nonzero marked vector in the second block,
giving $B^2$ choices. Otherwise the second must be in $Q$. The first must
then complete with $a$ and has $B/q$ choices independently of the last
coordinate added to $a$, since its span contains $f$.

Putting $x_d=IU/B^2$ yields
\[
 x_d=\frac{d}{d+1}\frac{q^{d+1}-1}{q^{d+1}-q},\qquad
 R_{ef}=\frac{4x_d}{2x_d+1+1/q}\longrightarrow\frac{4q}{3q+1}.
\]
This proves Theorem 1. For $q\ge3$ the last limit is at least $6/5$, whereas
the binary upper bound in Theorem 1 is strictly below $6/5$. Together with
Section 5 this gives $\alpha_{\F_2}<\alpha_K$ whenever $|K|>2$.
\hfill$\square$

\newpage
\head{7}{Scope, verification and sources}
\labelt{A code interpretation.} The small-field estimate also holds if there
is a code on an alphabet of size $q$ for which restriction to every basis is a
bijection onto all assignments on that basis. Relabel symbols separately at
each coordinate so that one word is all zero. For $B\in O$ take the unique
word zero on $B$ and equal to $1$ on $f$. Its value on $e$ is nonzero by
injectivity on $B+e$. If two common sets form a swap and receive the same
value, injectivity on $I+e+f$ makes their words identical. That word vanishes
on $S$, contradicting the value $1$ on $f$. Thus any two distinct classes of
common sets in a clique must use disjoint sets of nonzero symbols. This
proves the $q-1$ bound without any linearity assumption. Repeated coordinates
handle parallel copies.

\labelt{Formal statements.} The accompanying proof package records the theorem signatures and axiom checks. The Lean proof
works with Mathlib's \textit{Matroid} and its basis axiom. It proves the
inequality from (2), discarding the last two nonnegative terms. In the
unrestricted case it uses an equivalent scalar minimization. For the field
bound it uses the supporting lines in Section 4 directly on the class sums.
The generic-row construction and the limit over positive block ranks are
also formalized. For Section 6 the files prove the cell decomposition and
the lower bound using a counting inequality sufficient for the limit. The refinement (4) and its strictness argument are given
here as ordinary mathematical deductions. The formal comparable-pair result
records the non-strict inequality $t^2\le b(p-b)+bt$.

\labelt{Context.} The method was motivated by Leake and Li's use of the
Bochner method [3]. Their Theorem 27 treats inclusion probabilities in
graphic independent sets. Here we balance transfers on bases of a
deletion-contraction minor and use the two possible intermediate sets.
The distinction matters when discussing odds ratios. Independent mathematical review and a priority check remain appropriate.

\br
{\small
\rref{1}{J. Huh, B. Schr\"oter and B. Wang,
\href{https://doi.org/10.4171/JEMS/1119}{\emph{Correlation bounds for fields and matroids}},
J. Eur. Math. Soc. 24 (2022), 1335--1351, Theorems 5 and 7 and the questions
on p. 1339.}

\rref{2}{ICARM, \href{https://matroid-correlation-constants.icarm.cloud/mathematics}{\emph{Matroid correlation constants: mathematics}},
counting identities and Family 1, A. Divoux and S. Wang, August 2026.
See also the \href{https://matroid-correlation-constants.icarm.cloud/families}{family catalogue}.}

\rref{3}{J. Leake and A. Li, \href{https://arxiv.org/abs/2611.05228}{\emph{Beyond the Bochner Method}},
arXiv:2611.05228 (2026), Section 5.}

\br
\textit{Acknowledgment.} This research used the records and mathematical resources
of the NSF Institute for Computer-Aided Reasoning in Mathematics (ICARM),
NSF DMS 2425401. 
}
\end{document}